\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Sharp Exponent for Arithmetic Progression Discrepancy},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\TV}{\operatorname{TV}}
\title{The Sharp Exponent for Arithmetic Progression Discrepancy}
\author{Samuel Korsky}
\date{December 3, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent For every $g\colon\N\to(0,\infty)$ with $\sum_{d\ge1}g(d)^{-2}<\infty$, we construct a coloring of the positive integers for which every finite arithmetic progression of common difference $d$ has discrepancy $O(g(d))$. Together with Roth's lower bound $c\sqrt d$ for infinitely many $d$, this shows that $1/2$ is the infimum of the exponents $p$ for which discrepancy $O(d^p)$ is attainable.
\end{abstract}

\section{Introduction}

Color each positive integer red or blue. On a finite arithmetic progression, the discrepancy is the absolute difference between the numbers of red and blue terms. An alternating coloring keeps the discrepancy on every interval at most one, but its even terms all have the same color. Erd\H{o}s asked how well one coloring can balance progressions of every common difference. More precisely, for a coloring $f\colon\N\to\{-1,1\}$ put
\[
 \D_f(d)=\sup_{a,m\ge1}\left|\sum_{j=0}^{m-1} f(a+jd)\right|.
\]
How slowly can $h(d)$ grow if $\D_f(d)\le h(d)$ is to hold for all $d$? The starting point $a$ and the number of terms $m$ are unrestricted, even when $d$ is small. This is Erd\H{o}s problem 177 in Bloom's collection~\cite{bloom}.

In 1966 Erd\H{o}s~\cite[p.~137]{erdos} reported that Cantor, Schreiber, Straus and he had independently constructed such colorings. The construction gives $h(d)\le C^d d!$ for an absolute $C$. He returned to the question in 1973~\cite[p.~121]{erdos73} and again with Graham~\cite{eg}. Beck~\cite{beck81} reduced the bound to $\exp(O((\log d)^2))$. In 2017 he obtained the polynomial bound $O_\varepsilon(d^{8+\varepsilon})$ for every $\varepsilon>0$ by applying a theorem on balancing infinite sequences of vectors~\cite{beck17}.

\begin{theorem}\label{th:weights}
There is an absolute constant $C$ with the following property. If $g\colon\N\to(0,\infty)$ satisfies $V^2=\sum_{d\ge1}g(d)^{-2}<\infty$, there is a coloring $f\colon\N\to\{-1,1\}$ such that
\[
 \D_f(d)\le C Vg(d)\qquad(d\ge1).
\]
\end{theorem}

Taking $g(d)=d^p$ gives $\D_f(d)=O_p(d^p)$ for every $p>1/2$, since $\sum_{d\ge1}d^{-2p}$ converges. Roth~\cite{roth} proved that every coloring of $\{1,\ldots,N\}$ has a progression of discrepancy at least $cN^{1/4}$ with common difference $d\le\sqrt N$. If $\D_f(d)$ is finite for each $d$, these differences must be unbounded as $N$ grows. Since $N^{1/4}\ge\sqrt d$, this gives $\D_f(d)\ge c\sqrt d$ for infinitely many $d$. The same conclusion holds if some $\D_f(d)$ is infinite, since splitting a progression into $k$ progressions of difference $kd$ gives $\D_f(d)\le k\D_f(kd)$. Whether a single coloring can attain $\D_f(d)=O(\sqrt d)$ remains open.

Matou\v{s}ek and Spencer~\cite{ms} matched Roth's $N^{1/4}$ bound on a finite interval. Beck and Spencer~\cite{bs} treated progressions of arbitrary length with common difference below a prescribed cutoff $D$. For each $D\ge2$ their coloring attains $O(\sqrt d\,(\log D)^{7/2})$ for every $d\le D$ (see also~\cite[Theorem~4.6]{dsw}).

We express the coloring as a product of linear operators applied to real variables. Summing along a class cancels a difference in one of the factors. We then recover each running sum by successively bisecting a block and comparing the averages on its two halves. Blocks of the same size are disjoint, which gives both estimates needed to choose the signs.

\section{Bounding the progression sums}\label{sec:ap}

The following finite-dimensional lemma lets us impose the sign requirement and bounds on several linear forms at once. We prove it in Section~\ref{sec:sign}. We use the Euclidean norm $\|\cdot\|_2$ for vectors and for square-summable sequences. A strictly lower triangular matrix has zero entries on and above the diagonal.

\begin{lemma}\label{lem:sign}
There is an absolute $\delta>0$ with the following property. Let $P$ be a strictly lower triangular $N\times N$ matrix and $\mathcal B$ a finite list of vectors in $\R^N$. Assume that each column $j$ satisfies
\begin{equation}\label{eq:budget}
 \sum_i P_{ij}^2+\sum_{b\in\mathcal B} b_j^2\|b\|_2^4\le\delta .
\end{equation}
There exists $x\in\R^N$ such that $(I-P)x\in\{-1,1\}^N$ and $|b\cdot x|\le1$ for every $b\in\mathcal B$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{th:weights}]
Write $w_d=g(d)^{-2}/V^2$, so $\sum_d w_d=1$. We seek a bound $C/\sqrt{w_d}$. Work first on the positions $0,\ldots,N-1$, and extend each input $x\in\R^N$ by zeros to the right. All sequences are taken to be zero at negative indices. Fix a small absolute number $0<\alpha<1/2$, to be chosen below, and put $a_d=\alpha w_d$ and $r_d=1-a_d$.

\smallskip
\noindent\emph{Making the running sums manageable.} Let $U$ shift a sequence one place to the right, so $(Uv)_n=v_{n-1}$. For $1\le d\le N$ set
\[
 T_d=(I-U^d)(I-r_d U^d)^{-1},\qquad T=\prod_{d=1}^N T_d,\qquad y=Tx.
\]
Here $(I-rU^d)^{-1}=\sum_{k\ge0}r^kU^{kd}$ for $0<r<1$, so all the factors commute. The numerator $I-U^d$ takes a difference between consecutive positions in the same residue class. It cancels when we sum $y$ along that class. The denominator replaces an ordinary running sum by one with geometrically decreasing coefficients.

Since $U^d$ preserves the norm, expanding squares gives
\[
 \|(I-rU^d)v\|_2^2=(1-r)^2\|v\|_2^2+r\|(I-U^d)v\|_2^2 .
\]
Thus the operator norm of $T_d$ is at most $r_d^{-1/2}\le e^{a_d}$. Every product of a subset of the factors has norm at most $M=e^\alpha<2$. Let $e=(1,0,\ldots)$ and $h=Te$. The initial coefficient of each factor is one, so $h_0=1$ and $\sum_{n\ge1}h_n^2\le M^2-1$. The coefficient of $x_j$ in $y_n$ is $h_{n-j}$, since $T$ commutes with $U$. Hence on the first $N$ positions $y=(I-P)x$ for a strictly lower triangular matrix $P$, with
\begin{equation}\label{eq:pcol}
 \sum_i P_{ij}^2\le M^2-1\qquad(0\le j<N).
\end{equation}

\smallskip
\noindent\emph{Averages in one residue class.} Fix $d\le N$ and let $p_n=\sum_{k\ge0}y_{n-kd}$ be the running sum through $n$ in its residue class, with $p_n=0$ for $n<0$. Let $T^{(d)}$ denote the product of the factors other than $T_d$. Telescoping the factor $I-U^d$ gives
\[
 p=T^{(d)}(I-r_dU^d)^{-1}x .
\]
Choose the power of two $S$ with $1/a_d\le S<2/a_d$. For input $x=e$, the sequence on the right has norm at most $M/\sqrt{1-r_d^2}\le M\sqrt S$, since the vectors $U^{kd}e$ have disjoint supports.

Partition each residue class, starting at its first nonnegative member, into consecutive blocks of $S$ terms. Use every such block that meets $\{0,\ldots,N-1\}$, including all $S$ terms of its final block. The formula for $y$ defines $p$ even beyond $N-1$. On a block of size $S$ record the mean of $p$. Bisect the block repeatedly. For each pair of halves of size $s$, record half the difference of the right and left means. Each child's mean equals its parent's mean plus or minus this number. Following one position down to its singleton therefore expresses $p_n$ as the original mean plus one signed term for each smaller block size.

For a pair of halves of size $s$, pair each position in the right half with the position $sd$ earlier. The number recorded is the mean over the right half of the sequence
\[
 z_n=\tfrac12(p_n-p_{n-sd})=\tfrac12\sum_{\ell=0}^{s-1}y_{n-\ell d}.
\]
For input $e$ this sequence is $\tfrac12 T\sum_{\ell=0}^{s-1}U^{\ell d}e$, of norm at most $M\sqrt s/2$. Thus at every size $s=S,S/2,\ldots,1$, we record averages over disjoint sets of $s$ positions. The sequence being averaged has norm at most $M\sqrt s$ on input $e$. This includes $p$ itself at size $S$.

\smallskip
\noindent\emph{Choosing the signs.} At a fixed $d$ and $s$, let $v$ be the sequence just described for input $e$. For general input $x$ its value at $n$ is $\sum_{j=0}^{N-1}v_{n-j}x_j$. Write $A_B\cdot x$ for its mean over a set $B$ of $s$ positions. Each $A_B$ is an average of rows of norm at most $\|v\|_2$, so $\|A_B\|_2\le M\sqrt s$. For a fixed column $j$, Cauchy--Schwarz and disjointness give
\begin{equation}\label{eq:averages}
 \sum_B (A_B)_j^2\le \frac1s\sum_B\sum_{n\in B}v_{n-j}^2
 \le \frac{\|v\|_2^2}{s}\le M^2 .
\end{equation}

We want the bounds along one chain of blocks to sum to $O(\sqrt S)$. Start with $t_S=\sqrt S$ and decrease the bound by a factor $2^{1/4}$ at each bisection. This gives $t_s=(sS)^{1/4}$. Include $b=A_B/t_s$ in $\mathcal B$ for each average. The contribution of this size to the second sum in~\eqref{eq:budget} is at most
\[
 \frac{(M\sqrt s)^4}{t_s^6}\sum_B(A_B)_j^2
 \le M^6\cdot\frac{\sqrt s}{S^{3/2}} .
\]
Summing the geometric series over $s=S,S/2,\ldots,1$ gives at most $C_0/S\le C_0a_d$ for an absolute $C_0$, since $M<2$. Summing over $d\le N$ costs at most $C_0\alpha$. In view of~\eqref{eq:pcol}, we can fix $\alpha$ so small that $e^{2\alpha}-1+C_0\alpha\le\delta$. Lemma~\ref{lem:sign} now makes the first $N$ values of $y$ signs and bounds every recorded average by its assigned $t_s$.

For each $n<N$, add the bounds along its sequence of nested blocks. This gives
\[
 |p_n|\le\sum_{s=S,S/2,\ldots,1}(sS)^{1/4}
 \le\frac{\sqrt S}{1-2^{-1/4}}\le\frac{C}{\sqrt{w_d}} .
\]
The sum of $y$ on a progression from $a$ to $b$ of difference $d$ is $p_b-p_{a-d}$. Thus every progression in the first $N$ positions with $d\le N$ has the asserted bound, after enlarging $C$ by a factor of two.

Let $N$ tend to infinity and take a subsequence of these finite colorings that eventually agrees at each position. Such a subsequence exists by first fixing the sign at position zero on an infinite subsequence, then the sign at position one, and so on, and taking the diagonal subsequence. Each fixed finite progression lies in every sufficiently long initial segment, so its bound passes to the limit. Translating the positions by one gives the required coloring of $\N$.
\end{proof}

\section{Choosing signs under linear constraints}\label{sec:sign}

The proof of Lemma~\ref{lem:sign} adapts the splitting argument of Karingula and Lovett~\cite{kl} to allow a shift determined by the preceding signs. These shifts also occur in the signing theorem of OpenAI~\cite[Proposition~2.1]{oai}.

\begin{lemma}\label{lem:split}
Let $F$ be a finitely supported probability distribution on a Euclidean space, with mean $\mu$. Suppose that $F$ and its translate by $6u_j$ have total variation distance at most $1/6$ for each of the vectors $u_1,\ldots,u_n$. At each step let $q_j\in[-1/4,1/4]$ be prescribed as a function of the preceding signs. One can choose signs $\epsilon_1,\ldots,\epsilon_n$ such that $\mu+\sum_{j=1}^n(q_j+\epsilon_j)u_j$ lies in the convex hull of the support of $F$.
\end{lemma}

\begin{proof}
Use induction on $n$. For $n=0$ the mean is already in the convex hull. Write $u=u_n$. For each $z$, compare the masses $F(z-3u)$ and $F(z+3u)$. Put half the larger mass at $(z,0)$ and half the smaller at $(z,1)$. This defines a distribution with mean $(\mu,\beta)$, where its mass at height one is
\[
 \beta=\tfrac12\sum_z\min\{F(z-3u),F(z+3u)\}
       =\tfrac12\bigl(1-\TV(F,F+6u)\bigr)\ge 5/12 .
\]
Here $F+v$ denotes the translate by $v$ and total variation is half the sum of the absolute differences of the masses. Sorting two pairs of numbers in the same order can only decrease the sum of the absolute differences between corresponding entries. Applying this at each $z$ shows that the new distribution and its translate by $(6u_j,0)$ are still at distance at most $1/6$ for every $j<n$.

Apply the induction hypothesis to the first $n-1$ directions in the larger space. The resulting point $(v,\beta)$ is a convex combination of support points. The weights at height one sum to $\beta$. For each point $(z,0)$ in the combination, send its weight to an available point $z-3u$ or $z+3u$ of the original support. Together these choices displace the horizontal coordinate by $b u$ with $|b|\le3(1-\beta)\le7/4$. At every point $(z,1)$ both choices are available, so splitting these weights allows any further displacement $t u$ with $|t|\le3\beta$. The preceding signs now determine $q_n$. Since $|q_n-b|\le2$, one of $q_n-1$ and $q_n+1$ lies within one of $b$. Since $3\beta\ge1$, the corresponding $v+(q_n+\epsilon_n)u$ is in the convex hull of the original support.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sign}]
The $j$th coordinate of $Px$ depends only on the earlier coordinates of $x$. Hence we may recursively prescribe $x_j=q_j+\epsilon_j$, where $q_j$ is $(Px)_j$ rounded to the nearest point of $[-1/4,1/4]$. It suffices to choose signs that put $x$ in a convex set on which $|(Px)_i|\le1/4$ and $|b\cdot x|\le1$ for all $b\in\mathcal B$. There the recursion gives $x_j=(Px)_j+\epsilon_j$ exactly.

To construct the set, form a list $\mathcal A$ from $\mathcal B$, the rows of $4P$, and the vectors $e_j/L$, where $e_j$ are the coordinate vectors and $L\ge1$ will be a large absolute constant. Omit zero rows. Then $K=\{x:|a\cdot x|\le1\text{ for all }a\in\mathcal A\}$ is compact, convex and contains a neighborhood of zero. From~\eqref{eq:budget},
\begin{equation}\label{eq:rows}
 \sum_{a\in\mathcal A}a_j^2\min\{1,\|a\|_2^4\}\le16\delta+L^{-6}\qquad\text{for every }j .
\end{equation}
We construct an even probability density $p$ on $K$ that changes little under a translation in any coordinate. Define $h(u)$ to equal $1$ for $|u|\le1/2$, $\cos^2(\pi(|u|-1/2))$ for $1/2<|u|<1$, and $0$ for $|u|\ge1$. For a fixed $R>0$ put
\[
 p(x)=Z^{-1}\exp\!\left(-\frac{\|x\|_2^2}{2R^2}\right)\prod_{a\in\mathcal A}h(a\cdot x),
\]
where $Z$ normalizes the integral to one. The function $h$ is even and log-concave, meaning that $\log h$ is concave on its interval of positivity. Writing $\varphi=-\log h$ on $(-1,1)$, integration by parts in coordinate $j$ gives, for $X$ distributed with density $p$,
\begin{equation}\label{eq:energy}
 4\int_{\R^N}|\partial_j\sqrt p|^2
 = R^{-2}+\sum_{a\in\mathcal A}a_j^2\,\mathbb E[\varphi''(a\cdot X)] .
\end{equation}
Indeed, inside the support, $\partial_j^2p=p\big((\partial_j\log p)^2+\partial_j^2\log p\big)$. The integral of $\partial_j^2p$ is zero. The first derivatives agree across the joins $|a\cdot x|=1/2$ and vanish at the outer boundary, so integrating this identity introduces no boundary terms.

To bound a summand, remove the factor $h(a\cdot x)$ and normalize the remaining density. Under this new law the linear form $a\cdot x$ has a density $q$ proportional to
\[
 e^{-u^2/(2R^2\|a\|_2^2)}\,k(u),
\]
where $k$ is even and nonincreasing on $[0,\infty)$. To see this, write $x=ua/\|a\|_2^2+v$ with $v\perp a$. After extracting the displayed Gaussian, the remaining integrand is log-concave in $(u,v)$ and invariant under $(u,v)\mapsto(-u,-v)$. Integration in $v$ preserves log-concavity by Pr\'ekopa's theorem~\cite[Theorem~3.3]{sw}. Its integral $k$ is therefore even and decreases away from zero.

Consequently $q(u+1/2)\le e^{-1/(8R^2\|a\|_2^2)}q(u)$ for $0\le u\le1/2$. On $1/2<|u|<1$ we have $\varphi''(u)h(u)=2\pi^2$, and $\varphi''$ is zero on $|u|<1/2$. Comparing the two intervals and using evenness gives
\[
 \mathbb E[\varphi''(a\cdot X)]
 =\frac{2\pi^2\int_{1/2<|u|<1}q(u)\,du}{\int h(u)q(u)\,du}
 \le 2\pi^2 e^{-1/(8R^2\|a\|_2^2)}
 \le C_R\min\{1,\|a\|_2^4\}.
\]
Choose $R$ large, then choose $L$ large and $\delta$ small. Equations~\eqref{eq:rows} and~\eqref{eq:energy} give $\|\partial_j\sqrt p\|_2\le 1/36$ for every $j$. Fix $j$ and let $p_j(x)=p(x-6e_j)$ be the density obtained by shifting $p$ by six units in the $j$th coordinate. For the first inequality below, factor $p-p_j=(\sqrt p-\sqrt{p_j})(\sqrt p+\sqrt{p_j})$ and apply Cauchy--Schwarz, using $\|\sqrt p\|_2=\|\sqrt{p_j}\|_2=1$. For the second, integrate $\partial_j\sqrt p$ along the segment from $x-6e_j$ to $x$ and take the $L^2$ norm. The triangle inequality gives a factor of six because the segment has length six and translation preserves the $L^2$ norm. Thus
\[
\TV(p,p_j)\le \|\sqrt p-\sqrt{p_j}\|_2\le 6\|\partial_j\sqrt p\|_2\le \frac{1}{6}.
\]

Finally round each coordinate of $X$ to the nearest multiple of $1/m$. The resulting law has finite support and mean zero by symmetry. Rounding commutes almost surely with translation by $6e_j$, and applying the same map to two laws cannot increase their total variation distance. Lemma~\ref{lem:split} now gives signs for which $x$ belongs to the convex hull of the rounded support. This hull lies within distance $\sqrt N/m$ of $K$ by convexity. There are only finitely many sign strings and each determines $x$ by the same recursion for every $m$. Choose a string occurring for infinitely many $m$. Its point $x$ belongs to $K$ because $K$ is closed. This completes the proof.
\end{proof}

\end{document}